\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbf P}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\End}{\operatorname{End}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\hypersetup{pdftitle={Arithmeticity of even-dimensional Calabi--Yau attractors and attractive K3 points},pdfauthor={Christopher D. Long}}
\author{Christopher D. Long}
\date{29 December 2026}
\title{Arithmeticity of even-dimensional Calabi--Yau attractors\\and attractive K3 points}
\begin{document}
\maketitle
\begin{abstract}
We study polarized Calabi--Yau varieties of dimension $2m\ge 4$ with a nonzero rational class supported in the two extreme Hodge types. Assuming a linear period test and descent of isolated Hodge loci, we show that such a variety has a number-field model exactly when the smallest rational Hodge summand containing the top line has no component of type $(2m-1,1)$. In that case only the extremes and $(m,m)$ can occur. A finite subgroup of the Hodge cocharacter accounts for the middle type. In charge rank one the derived Mumford--Tate group of this summand is the full special orthogonal group, and the projective top period is generic on its isotropic quadric. For a rank-five fourfold system with all five Hodge numbers equal to one, arithmeticity in charge rank one is equivalent to the attractive K3 condition.
\end{abstract}



\section{The classification}
Fix $k=\overline{\Q}\subset\C$. Let $(X,H)$ be a connected smooth projective polarized complex $n$-fold with $K_X\simeq\mathcal O_X$, $h^{1,0}=0$ and $n=2m\ge4$. Put
\[
 V=H^n(X,\Q),\qquad L=H^{n,0},\qquad B=L+\bar L,\qquad
 r=\dim_\Q(V\cap B).
\]
Let $T$ be the smallest rational Hodge substructure of $V$ containing $L$ after complexification. Polarizability gives a rational Hodge complement. The line $L$ belongs to a single simple summand of any simple decomposition of $T$ since $h^{n,0}=1$. Minimality therefore makes $T$ simple. Write $T^{a,b}=T_\C\cap H^{a,b}$. The polarization $H$ is an ample line bundle. Arithmetic means that the polarized pair has a model over some number field with the specified complex fibre.

We call $r>0$ the extreme-charge condition. This is the direct extension of the extreme-plane condition of Moore \cite[(2.38)]{Mo}, as used in \cite{L}. In higher dimensions it is more restrictive than orthogonality to $H^{1,n-1}$ together with a nonzero top component as in Lam--Tripathy \cite[Definition 2.0.1]{LT}. It imposes no equations for a physical flux potential.

\begin{theorem}\label{main}
Assume the linear period test (P) and the isolated-point assertion (D) specified in Section~\ref{inputs}. If $r>0$, the following are equivalent.
\begin{enumerate}
\item $(X,H)$ is arithmetic.
\item $T_\C=L\oplus T^{m,m}\oplus\bar L$.
\item $T^{n-1,1}=0$.
\end{enumerate}
In fact (3) implies (1) without any charge assumption. The implication from (1) to (2) for a charge uses only (P) and holds for any smooth projective arithmetic $n$-fold with $h^{n,0}=1$.
\end{theorem}

Here $r\le 2$ by extension of scalars, and $r=2$ exactly when $B$ is rational, in which case $T_\C=B$. This case of descent was already treated in \cite[Theorem 1.1]{L}. The difficulty for $r=1$ is that the two terms in the differentiated period relation can meet in the middle. We show that this is the only additional type even after taking the full rational Hodge span. If this type has dimension $d$ in $T$, the field of projective top periods then has transcendence degree $d$ under (P).

The rank-one hypothesis matters in the fourfold application. Jockers, Kotlewski and Kuusela \cite[Sections 3.4--3.7]{JKK} studied a rational splitting at the symmetric Hulek--Verrill parameter. The companion calculation \cite[Theorems 1.1 and 1.2, Corollary 1.3]{HV} concerns the smooth cover. It supplies a rational direction and, under a finite-orbit hypothesis, excludes a second one. We do not use that calculation in the proofs.

\section{Comparison inputs and descent}\label{inputs}
All comparison-dependent statements use the following explicit inputs. We separate their roles because they concern different base fields and different directions of the criterion.

\paragraph{Linear test (P).}
Write $c$ for Betti-to-de Rham comparison over $\C$. For a weight-zero tensor construction $U$ in smooth projective cohomology over $k$ with Tate twists, let $t=c^{-1}u$ be the Betti image of an algebraic de Rham vector. A rational row vanishing at $t$ vanishes on the smallest rational Hodge substructure containing $t$ after complexification \cite[Proposition 5.2]{L}. In particular it vanishes on the complex orbit for the joint Mumford--Tate group of the factors and the Tate line.

\paragraph{Isolated points (D).}
Let $S$ be smooth and quasi-projective over $k$, and let $V$ be middle cohomology in a smooth projective family over $S$. On a simply connected analytic chart take a nonzero integral flat row on $\End V$ (using the free integral lattice). An isolated point of its type-$(0,0)$ locus belongs to $S(k)$. This is a special case of Zhang--Yang \cite[Theorem 3.1]{ZY} under their (A1)--(A2). Indeed $\End V$ is a polarizable integral variation of weight zero obtained by tensor product and duality. We need only the germ for the specified row, even if another component of the union of all Hodge loci passes through that point.

The proof of (P) in \cite[Sections 2 and 5]{L} invokes the comparison and orbit estimates of \cite[Sections 5--6]{M}. The moving argument in \cite{ZY} has its own stated arithmetic hypotheses. Appendix~\ref{alternate} gives the descent implication also under the moving inputs of \cite[Sections 2--3]{L}, using \cite[Sections 4--6]{M}. These recent results depend in turn on the adelic comparison work \cite{Ad}. We use them as external inputs and do not verify the underlying comparison theory here.

\begin{lemma}\label{proj}
In the setting of (D), assume $h^{n,0}=1$ and the top period differential is injective at $x$. Let a rational Hodge projector $P$ at $x$ act as the identity on $L$ and as zero on $H^{n-1,1}$. Then $x$ belongs to $S(k)$ under (D).
\end{lemma}
\begin{proof}
Continue $P$ as a flat endomorphism on a chart. For a positive integer $b$ clearing denominators the row $e(A)=b\Tr(PA)$ is integral and nonzero by evaluation at the identity. The trace pairing is a perfect pairing of weight-zero Hodge structures, so this row is Hodge exactly where $P$ is Hodge. At such a point $y$ the idempotent acts as zero or one on the top line, and near $x$ it acts as one by continuity.

In a flat marking choose a holomorphic generator $v(y)$ of the top line. The row locus near $x$ is contained in the zero set of $(P-I)v(y)$. At $x$, modulo $L$, the differential of this expression is minus the top period differential evaluated at $v(x)$ by transversality and the action on $H^{n-1,1}$. It is injective. Thus $x$ is isolated, by selecting independent component equations. Apply (D). This is the differential test of \cite[Lemma 3.1]{L} in the fixed-projector case.
\end{proof}

\begin{proof}[Proof of $(3)\Rightarrow(1)$ in Theorem~\ref{main}]
If $T^{n-1,1}=0$, take a rational Hodge projector onto $T$. Its restriction to $H^{n-1,1}$ vanishes. We recall how to apply Lemma~\ref{proj} without a given family, following \cite[Section 4]{L}.

Embed $X$ by a complete very ample power of $H$ and take the open Hilbert scheme of smooth connected fibres. The normal sequence identifies the kernel of the embedded Kodaira--Spencer map with the image of the restricted ambient vector fields. These all come from projective vector fields by the Euler sequence, completeness of the embedding and $H^1(X,\mathcal O_X)=0$. Hence the kernel is exactly the orbit tangent.

In an affine chart over $k$ choose as many affine linear equations through the point as the dimension of its projective orbit, with differentials forming a basis on the orbit tangent. The orbit is smooth. Perturbing all coefficients, including constants, into the dense field $k$ gives a nearby transverse intersection on this same orbit by the implicit function theorem. For orbit dimension zero keep the point. The reduced $k$-closure of the resulting point lies on the perturbed equations. The point is generic over $k$ in this closure and belongs to a smooth open by characteristic zero. On that open the Kodaira--Spencer map at the point is injective by transversality to the orbit. This argument allows a singular Hilbert scheme.

Contraction by a volume form identifies $T_X$ with $\Omega_X^{n-1}$ and induces the top period differential on deformation classes. Lemma~\ref{proj} on the smooth open therefore gives a $k$-model. The transported $H$ itself descends since the Picard scheme is locally of finite type with zero tangent spaces, and $k$ is algebraically closed. In particular no choice of a root over a prescribed number field is needed. Ampleness descends, and finite presentation gives the polarized pair over some number field.
\end{proof}

\section{The middle type}
The implication $(2)\Rightarrow(3)$ is immediate since $m\ge2$. For $(1)\Rightarrow(2)$ assume (P), a nonzero charge and a number-field model. Choose algebraic top de Rham generators on $X$ and the conjugate variety $X'$, with Betti images $v,v'$. Put $V'=H^n(X',\Q)$. Let $j:V'\to V$ be the rational pullback induced by the antiholomorphic identification. Its complex-linear extension exchanges Hodge indices. Write $w=jv'$ and $\gamma=av+bw\in V$ for a nonzero charge. Reality forces $ab\ne0$.

Let $M$ be the joint Mumford--Tate group of $V,V'$ and the Tate line. As in \cite[Section 5]{L}, apply (P) row by row on $(V\otimes V')(n)$ to
\[
 z\otimes z'\longmapsto\gamma\wedge z\wedge jz',
\]
trivializing the Betti Tate line. The pure tensor of the two de Rham generators and a Tate generator has Betti image a nonzero multiple of $v\otimes v'$. The rational map kills this image. The kernel contains the smallest rational Hodge substructure containing it after complexification and this substructure is stable under $M$ by the defining minimality of $M$. No Hodge compatibility of $j$ is being assumed. The wedge vanishes along the orbit of the tensor, with $\gamma$ held fixed. Differentiating for $(D,D')\in\Lie M_\C$ gives
\[
 aDv+bjD'v'\equiv0\pmod B.
\]
Indeed, the Tate term is a scalar times a vanishing wedge, and the remaining equation is the displayed combination wedged with $v\wedge w$, up to sign. The two Lie components have the same Hodge degree for a homogeneous element because we are using the joint group. For Hodge degree $(-s,s)$, $0<s<n$, the summands have types $(n-s,s)$ and $(s,n-s)$. If $s\ne m$ they both vanish. Also $Dw=0$ for such $s$ by degree. Conjugation gives the corresponding assertion for positive degrees since $\gamma$ is real. Shifts of absolute value greater than $n$ act trivially. Thus every graded summand whose shift is not divisible by $m$ kills $\gamma$.

\begin{lemma}\label{central}
Let a connected complex algebraic group $G$ act linearly and algebraically on a finite-dimensional vector space. Let $\mu:\mathbb G_m\to G$ be a cocharacter and $\boldsymbol\mu_m$ the group of $m$th roots of unity. Suppose $u$ is fixed by $\mu(\boldsymbol\mu_m)$ and every adjoint degree outside $m\Z$ kills $u$. Then $Gu$ lies in the fixed space of $\mu(\boldsymbol\mu_m)$.
\end{lemma}
\begin{proof}
For $C=Z_G(\mu(\boldsymbol\mu_m))^\circ$, its Lie algebra is the sum of the degrees in $m\Z$, so $(\Lie C)u=(\Lie G)u$. The orbit $Cu$ has the dimension of the irreducible orbit $Gu$ in characteristic zero and is dense in it. It lies in the closed fixed space.
\end{proof}

Apply the lemma on $V_\C$ with $G=M_\C$ and the Hodge cocharacter acting by $z^p$ on $H^{p,q}$. The Mumford--Tate group is connected since its identity component already contains the Hodge torus. Both terms of $\gamma$ are fixed by the finite subgroup. The fixed space is precisely the sum of the extreme and middle types. The span of the orbit of the rational $\gamma$ is rational. Indeed the annihilating rows form the kernel of the rational map sending $\lambda$ to the regular function $g\mapsto\lambda(g\gamma)$, and taking this kernel commutes with scalar extension. It lies in $T_\C$ and contains $L$ by the two distinct characters of the Hodge torus. Being stable under that torus, it therefore equals $T_\C$. This proves (1) implies (2) and completes Theorem~\ref{main}.

\section{The rank-one group and periods}\label{orthogonal}
The orthogonal calculation is related to Zarhin's theorem for Hodge structures of K3 type \cite{Zar}. For even $m$ the Weil operator on the three types is the identity. Simply relabelling the types as those of weight two can destroy polarizability. We give a Lie algebra proof in the original grading.

\begin{proposition}
If $r=1$ and (2) of Theorem~\ref{main} holds, then $\End_{\rm HS}T=\Q$ and the derived Mumford--Tate group on $T$ is $\SO(T,Q)$ for a polarization $Q$. Write $k([L])$ for the field over $k$ generated by the ratios of the coordinates of a generator of $L$ to any one nonzero coordinate in a rational basis. If also $X$ is arithmetic and (P) holds, then
\[
 \operatorname{trdeg}_k k([L])=\dim T-2=\dim T^{m,m}.
\]
\end{proposition}
\begin{proof}
Any Hodge endomorphism preserves the rational charge line. Subtracting its rational scalar there gives an endomorphism with kernel, hence zero by simplicity. Thus $T_\C$ is irreducible for $\MT(T)_\C$ by reductivity and scalar commutant (the commutant commutes with extension of scalars).

Use the Lie algebra of the derived group. It lies in $\mathfrak{so}(T_\C,Q)$ and acts irreducibly because the connected centre acts by scalars. Write $T_\C=\C v+E+\C w$, with $E=T^{m,m}$ and $Q(v,w)=1$ after rescaling. The only possible nonzero shifts in the orthogonal algebra are $\pm m$, as seen from $\bigwedge^2 T_\C$ after adjusting the weight. In particular the would-be shifts $\pm 2m$ would require wedging a line with itself. The negative part is contained in $w\wedge E$, and the positive part in $v\wedge E$. In the enveloping algebra order negative, zero and positive factors from left to right. The positive part kills $v$ and degree zero preserves its line. By irreducibility $v$ generates. By the Poincar\'e--Birkhoff--Witt theorem the component of its generated module in $E$ must come from exactly one negative factor. The map $w\wedge E\to E$ given by action on $v$ is an isomorphism up to sign. Hence the full $w\wedge E$ occurs and likewise its conjugate. Their brackets give $v\wedge w$ using a nonisotropic element of $E$ and then all of $\bigwedge^2 E$. Here $E\ne0$ since $r=1$. This proves the group assertion. The argument does not regrade a definite form as a K3 polarization.

The joint group on $V$ and the Tate line projects onto $\MT(T)$ by minimality of the Mumford--Tate group on each side. Its action on $T$ is by similitudes. Since $\dim T\ge3$, Witt extension gives transitivity of the special orthogonal group on isotropic lines over $\C$ (correct the determinant by a reflection fixing the target line if needed). The orbit of $[v]$ is the full smooth isotropic quadric in $\PP(T_\C)$, of dimension $\dim T-2$. A rational homogeneous equation of degree $d$ on $V$ vanishing at $v$ propagates to the orbit by (P) on $V^{\otimes d}(md)$, by polarization of the equation to a rational tensor row. The top form can be chosen over $k$ and the nonzero Tate scalar does not affect vanishing. We work on the full tensor power so no de Rham realization of the projector onto $T$ is required. For an equation over $k$ take the product of its coefficient conjugates over a finite normal field. Irreducibility forces one factor to vanish on the quadric, then all by rationality of the quadric. Equations on $T$ extend by a rational projection. This proves genericity over $k$.
\end{proof}

\section{Rational directions and attractive K3 points}

\begin{proposition}\label{signs}
Suppose $T_\C=B\oplus T^{m,m}$. If $c$ is any rational involution of $T$ whose complex-linear extension interchanges $L$ and $\bar L$ and preserves $T^{m,m}$, then
\[
 r=\#\{\epsilon\in\{1,-1\}:\dim_\Q\ker(c-\epsilon I)=1\}.
\]
In particular a rational direction exists precisely when there exists such an involution with a one-dimensional eigenspace.
\end{proposition}
\begin{proof}
Each sign occurs once on $B$, so a one-dimensional eigenspace gives a rational direction. Conversely, the rational space of charges is $c$-stable. Any nonzero rational eigencharge $\gamma$ spans the part of $B$ of its sign. It is nonisotropic for a polarization, since its two nonzero extreme components pair nontrivially. If the rational eigenspace were larger, it would contain a nonzero rational vector orthogonal to $\gamma$. Such a vector lies in $T^{m,m}$, contradicting simplicity of $T$. Counting signs proves the formula.

For the existence statement, a charge gives the rational orthogonal involution equal to $+1$ on its line and $-1$ on the orthogonal complement. It preserves the middle type and swaps the two isotropic lines in $B$ because it is an isometry of determinant $-1$ on that nondegenerate plane.
\end{proof}

More generally let $W\subset V$ be a rational Hodge summand containing $L$, with $\dim W^{m,m}=1$. Write $D=W^{m,m}$ and let $A$ be the sum in $W_\C$ of all types other than the extremes and the middle. We use a polarization restricted to $W$.

\begin{corollary}\label{one}
Rationality of $A$ implies arithmeticity under (D), without any charge assumption. For $r=1$ the converse holds under (P). If $A$ is rational and $W$ admits a rational involution interchanging types $(p,q)$ and $(q,p)$, then $r=2$ when $D$ is rational and $r=1$ otherwise, without comparison hypotheses.
\end{corollary}
\begin{proof}
If $A$ is rational its orthogonal complement $U$ in $W$ has complexification $B\oplus D$ and contains $T$. Now $T^{n-1,1}=0$. Conversely, for a rank-one arithmetic point (P) gives $T_\C\subseteq B\oplus D$ by Theorem~\ref{main}. Equality follows because $\dim T>2$. Its orthogonal complement in $W$ gives $A$.

For the last assertion $B$ is rational exactly when $D$ is, by orthogonality in $U$. The involution preserves $U$ by types. If $D$ is irrational then $T=U$, and the two eigenspaces have dimensions one and two. Apply Proposition~\ref{signs}.
\end{proof}

In a fourfold system $W$ with Hodge numbers $(1,1,1,1,1)$ this is exactly the attractive K3 (AK3) condition of \cite[Section 3.4, (3.62)]{JKK}, namely rationality of $W^{3,1}\oplus W^{1,3}$. After a Tate twist this gives a rank-two Hodge structure of K3 type. No algebraic correspondence with a surface is implicit. In charge rank one the arithmetic AK3 case has $\dim T=3$, so the projective period has transcendence degree one under (P).

The involution in Corollary~\ref{one} is complex-linear after extension from $\Q$, for instance geometric conjugation on a stable summand of a real model. Ordinary coefficient conjugation is insufficient. Here are explicit checks of the hypotheses in abstract polarized Hodge structures of weight four. On a positive plane the conjugate isotropic lines give types $(4,0),(0,4)$, and on a negative plane they give types $(3,1),(1,3)$. Middle lines are positive. All rational structures below use the standard coordinate bases.
\begin{itemize}
\item In a Euclidean three-space take $D$ along $(1,\sqrt2,\sqrt3)$ and the extreme plane perpendicular to it. Adjoin a rational negative plane. The AK3 condition holds, but there is no charge by rational independence of $1,\sqrt2,\sqrt3$.
\item With $D$ instead along $(1,\sqrt2,0)$ the only charge direction is the third axis. Reflection fixing that axis and negating its complement exchanges the extreme lines. Extend it by a reflection on the negative plane. This is the rank-one case.
\item Adjoin to a rational extreme plane the space with form $\operatorname{diag}(1,-1,-1)$. Take $D$ along $(2,\sqrt2,0)$ and use its negative orthogonal plane for the remaining two types. This gives rank two without AK3, since $D$ is irrational.
\end{itemize}
These examples make no assertion about geometric realizability.

\appendix
\section{An alternative descent argument}\label{alternate}
We give a second route to Lemma~\ref{proj} by adapting the projector argument of \cite[Sections 2--3]{L}. For the example in \cite{HV}, the finite-orbit hypothesis on middle Hodge classes follows directly from \cite[Corollary 4.1]{ZY} under (A1)--(A2). For a projector over a number-field fibre the same corollary applies on the square by Poincar\'e duality and K\"unneth. The alternative argument below also gives this last assertion.

\paragraph{Row comparison (R).}
We use the returns, low-height kernels, flag rules and row bound of \cite[Section 2, especially Lemma 2.1]{L}, in exactly its endomorphism setting. We spell out the application since the descent theorem stated there has a rank-two hypothesis. In the notation of that paper $G$ below is the ordinary Hodge filtration and $F$ is the additional filtration. For a fixed nonzero integral row $e$ on the weight-zero system $U$, killing $F^1$ and $G^1$ at the centre, the rank $q$ of its arithmetic dyadic orbit span gives a rational annihilator $D$ of codimension $q$, with low height, contained in $\ker e$. After passage to a constant-rank subsequence, the full-band quotient size on $U/D$ is at most $2Rq$ for a sufficiently wide band $[-R,R]$. For uniformly conditioned adapted frames and a low-height kernel the induced-flag formula \cite[(2.2)]{L} in weight zero gives size $2Rq+2\eta h_F+2(1-\eta)h_G$, with $h_F,h_G$ the sums of the quotient filtration indices and $1\ge\eta\ge\eta_0>0$. We also use monotonicity for stepwise inclusion, the wide-band and stability rules and the moving returns of that section. Low height and full-band size have the meanings in \cite[Section 2]{L}. The arithmetic group is that of the moving return variety over its number field, or the point Galois group in the algebraic point case.

\begin{lemma}\label{alternateproj}
In a smooth projective family with $h^{n,0}=1$ over a smooth quasi-projective $k$-base with immersive top period line at $x$, suppose a rational Hodge projector $P$ at $x$ is the identity on $L$ and zero on $H^{n-1,1}$. Under (R), $x$ is algebraic.
Moreover at a number-field fibre any rational Hodge projector has finite Galois orbit on its $2$-adic realization under (R), without the differential hypothesis.
\end{lemma}
\begin{proof}
In this appendix $V$ is the degree-$n$ cohomology of a family of $n$-folds. The zero projector has finite orbit. For a nonzero projector use $U=\End V$ and $e(A)=b\Tr(PA)$ for an integer $b>0$ clearing denominators. The trace pairing is perfect on the free endomorphism lattice. We have
\[
 e(1)=b\,\mathrm{rank}(P)\ne0,\qquad e(G^1)=0.
\]
For the first assertion suppose $x$ transcendental. As in \cite[Section 3]{L}, pass to a smooth affine open in its reduced $k$-closure and choose a regular function $f$ with transcendental value at $x$. Form the reduced $k$-closure of $(x,ec(x)^{-1})$ in the de Rham covector bundle with $\ell(1)=e(1)$. Take a smooth affine neighbourhood of this generic point on the closure. Use $F^0=U$, $F^1=\ker\ell$, $F^2=0$ on the de Rham side. This is transverse, and its first step at the Betti centre is $\ker e$. Include the ordinary comparison on $U(-n)$ as in \cite{L}, so that its Hodge indices are nonnegative. Use the common spread and markings of \cite[Sections 2--3]{L} before taking arithmetic images. The returns are smooth and geometrically connected over their respective number fields. Their maps are submersive in the prescribed coordinate $f$ on the fine sheet and the chosen lifts converge to the centre.

If $q\ge2$ infinitely often, pass to a constant-rank subsequence with $D_{\mathbb R}$ converging to $D_\infty$. The image filtration $J$ of $G$ modulo $(D_\infty)_\C$ satisfies $J^j+\overline{J^{1-j}}=(U/D_\infty)_\C$ by opposition and reality. Its index sum $\sum_{j=1}^n(\dim J^j+\dim J^{1-j}-q)$ is nonnegative. The index formula follows by counting each step in the range $[-n,n]$. Lift a basis adapted to $J$ in the corresponding steps of $G$. Use just these lifts in each step above $-n$, retaining the whole space at $-n$. The lifted vectors together with an orthonormal basis of $D_\C$ form a uniformly conditioned frame for this smaller flag by the limiting direct sum. Thus the induced indices remain those of $J$ even if the original quotient filtration jumps. For $F$ use $D\subset\ker e$. Its quotient has $q-1$ indices one and one index zero. Monotonicity and the size formula of (R) therefore bound the same size below by $2Rq+2\eta_0(q-1)$ with $\eta_0>0$, a contradiction. Hence $q=1$ eventually. Evaluating $eg=\lambda e$ at the invariant identity gives $\lambda=1$ in $\Q_2$, regardless of the valuation of $b\,\mathrm{rank}(P)$. Thus $P$ is fixed by nondegeneracy and invariance of the trace pairing.

Geometric invariance holds in the Betti lattice after clearing denominators, by injectivity of the free lattice into its completion. By the theorem of the fixed part \cite[Theorem 6.24]{FP} the $(0,0)$ component $A$ of the transported projector on each return at the chosen nearby point $y$ extends as a flat Hodge endomorphism there. As $y\to x$ these components tend to $P$. Differentiating the eigenline equation along the return map $p$ gives
\[
 (A|_{H^{n-1,1}}-aI)\,\theta_y(dp\,v)=0
\]
where $a$ is its eigenvalue on the top line and $\theta$ is the top period differential. At $(x,P)$ the first factor is $-I$ and the differential is injective. Both properties of full rank persist nearby. Hence $dp=0$, contradicting submersivity of $f\circ p$.

For the last assertion fix the variety over a number field and use the same covector closure over the point. If the covector is algebraic use the point version of (R). Otherwise choose a transcendental affine coordinate on its closure for the moving construction. The calculation through $q=1$ is unchanged. In the moving case the underlying cohomology is pulled back from the number field. The arithmetic fundamental group of a geometrically connected return variety surjects onto the Galois group of its ground field. One such return thus suffices to fix the projector over a finite extension. This argument uses arithmetic invariance before passing to geometric loops.
\end{proof}

Thus (R) may replace (D) for the descent statements of this paper. The choice between these proofs does not affect the input (P) used for necessity and periods.

\paragraph{Provenance.}
Christopher D. Long directed the research. OpenAI Codex developed the arguments, wrote the verification code, checked the references and generated most of the text. No part has been checked and understood by a human.

\end{document}